\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[top=2.6cm,bottom=2.4cm,left=2.7cm,right=2.7cm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb}
\usepackage{booktabs,multirow,array}
\usepackage{float}
\usepackage{framed}
\usepackage{enumitem}
\setlist{itemsep=2pt,parsep=0pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.4em}
\setlist[enumerate]{leftmargin=1.7em}
\usepackage[font=small]{caption}
\usepackage{xcolor}
\definecolor{teal}{HTML}{005B55}
\definecolor{ink}{HTML}{202324}
\definecolor{muted}{HTML}{4A5151}
\definecolor{hair}{HTML}{B3BABB}
\usepackage{tikz}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Deductive interpolation fails for the constant-free logic of Belnap's eight-element matrix},pdfauthor={AJ Ghergich}}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-2.6ex plus -1ex minus -.2ex}{0.9ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-2.0ex plus -.8ex minus -.2ex}{0.6ex plus .2ex}{\normalfont\normalsize\bfseries}}
\makeatother

\newenvironment{said}
  {%
   \MakeFramed{\advance\hsize-\width\advance\hsize-1em\FrameRestore}\small\noindent\ignorespaces}
  {\par\endMakeFramed}
\newenvironment{plaintheorem}
  {\par\addvspace{0.7\baselineskip}\noindent\textbf{Theorem.}\hspace{0.6em}\itshape\ignorespaces}
  {\par\addvspace{0.7\baselineskip}}
\newcommand{\qedbox}{\nobreak\hspace{0.3em}{\setlength{\fboxsep}{0pt}\setlength{\fboxrule}{0.5pt}\framebox{\rule{0pt}{0.62em}\rule{0.62em}{0pt}}}}
\newcolumntype{I}{!{\color{hair}\vrule width 0.4pt}}
\newcommand{\tightrules}{\setlength{\aboverulesep}{0pt}\setlength{\belowrulesep}{0pt}\renewcommand{\arraystretch}{1.2}}

\begin{document}
\begin{center}
{\Large\bfseries Deductive interpolation fails for the constant-free\\
logic of Belnap's eight-element matrix\par}
\vspace{1.1em}
{\normalsize AJ Ghergich\par}
\vspace{0.2em}
{\small\color{muted}December 24, 2026\par}
\end{center}
\vspace{0.4em}

\noindent{\color{teal}\rule{\linewidth}{0.7pt}}
\begin{center}\vspace{-0.75em}
\textbf{This result was produced and verified by AI agents
under human direction.}
Section 9 gives the full disclosure and the limits on the claim.
\end{center}\vspace{-0.75em}
\noindent{\color{teal}\rule{\linewidth}{0.7pt}}

\vspace{0.6em}
\begin{list}{}{\leftmargin=1.2em\rightmargin=1.2em\topsep=6pt}\item\relax\small
\textbf{Abstract.}
Wesley Fussner and Andrew Tedder end \emph{Revisiting Interpolation in Relevant
Logics} with an open question: it remains open whether M, the logic of Belnap's
eight-element matrix, has the deductive interpolation property. This note answers
the question. The answer is no. We give a premise and a conclusion that share
exactly one variable, $y$. The premise can count as true only when $y$ takes one
of four values; the conclusion can fail only when $y$ is one of two others, and
those two lists do not overlap, so the conclusion does follow from the premise.
An interpolant would have to be a formula in $y$ alone, counting all four values
of the first list as true and not counting the top value $1$ as true. No formula
in $y$ can do that, because the language cannot tell the value ${\mathrm{a}}$ and the
value $1$ apart. The argument is two short proofs by hand, each confirmed by a
computer check of every case. The example depends on the language having no
constants, as Fussner and Tedder's does. Adding the constants $\mathrm{t}$ and $\mathrm{f}$
kills it, and this note makes no claim either way about the property once
constants are allowed. Fussner and Tedder never print the table; the answer is
for the matrix printed by \'Swirydowicz, which Section 3 argues is the one they
mean.
\end{list}

\begin{list}{}{\leftmargin=1.2em\rightmargin=1.2em\topsep=6pt}\item\relax\footnotesize\itshape\color{muted}
Published to GitHub on December 24, 2026 to put the result on record with a date.
Not submitted to any journal. Wesley Fussner and Andrew Tedder were emailed on the
same day and had not replied when this version was finished. A separate AI model
checked the argument independently and found no gap; see Section 9.
\end{list}

\section{What this note shows}

Wesley Fussner and Andrew Tedder end their paper \emph{Revisiting Interpolation in
Relevant Logics} with an open question. Their last sentence is:

\begin{said}
In particular, it remains open whether M has the DIP.
\end{said}

\noindent
Two things in that sentence need unpacking before an answer can mean anything.

\textbf{M is a logic}, that is, a fixed set of rules saying which formulas it proves and
which arguments count as valid. This one is pinned down by a table of eight truth
values, first written down by Nuel Belnap. A table of values like that, together
with a list of which of those values count as true, is called a \textbf{matrix}. To read a
formula in a matrix you give each of its variables one of the values, work the
formula through the table, and see whether the answer is one of the values that
count as true.

Before the property itself, one more word. A conclusion \textbf{follows from} a premise
when every way of reading the variables that makes the premise count as true makes
the conclusion count as true as well. The logic also has a stricter test of its own,
set out in Section~4. Anything passing the strict test passes this one. The theorem
below is proved so that it holds on either test.

\textbf{DIP} is short for the \emph{deductive interpolation property}. A logic has it when
every valid argument can be split in half through its shared vocabulary. Suppose a
conclusion follows from a premise, and the two share at least one variable. The
property demands a go-between formula built only from the vocabulary the two sides
share. The go-between has two jobs: it must follow from the premise, and it must be
enough on its own to give the conclusion. A formula that does both is called an
\textbf{interpolant}. Everything the premise really contributes to the conclusion has to
pass through it, and it may mention nothing private to either side. Section~2 states
the property formally, and the appendix has a glossary of the main terms.

\textbf{This note answers the question. The answer is no.} For this logic, some valid
arguments cannot be split that way.

The argument is two short proofs by hand, each confirmed by a computer check of
every case. First the notation, then the outline.

Formulas are built from variables using four operations: \mbox{$\neg$ for \emph{not}},
\mbox{$\vee$ for \emph{or}}, \mbox{$\wedge$ for \emph{and}}, and
\mbox{$\rightarrow$ for \emph{if-then}}. Each of
the matrix's eight values is one possible reading a variable can take, and each
value has a name. Four of the eight count as true. Two of the names look like
formulas but are not: ${\mathrm{a} \wedge \mathrm{b}}$ and ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ are the printed names of single values,
and there is nothing in them left to compute.

We give a premise and a conclusion that share exactly one variable, called $y$. The
premise can count as true only when $y$ takes one of four values: ${\mathrm{a}}$, ${\neg \mathrm{a}}$,
${\mathrm{b}}$ or ${\neg \mathrm{b}}$. The conclusion can fail only when $y$ is one of two others: the
top value $1$, or ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ just below it. Those two lists do not overlap, so the
conclusion does follow from the premise. The property then asks for an interpolant,
and since $y$ is the only shared vocabulary, it would have to be a formula in $y$
alone. Such a formula would have to count all four values on the first list as true,
and not count $1$ as true. No formula in $y$ can do that. The reason is that the
language cannot tell ${\mathrm{a}}$ and $1$ apart. The pair $\{{\mathrm{a}}, {\neg \mathrm{a}}\}$ is a
two-element world that the four operations never lead out of, and so is the pair
$\{0, 1\}$. The two worlds match up value for value, with ${\mathrm{a}}$ and $1$ in the same
position and both counting as true. Any formula written in $y$ alone treats them
alike.

The example depends on the language having no \textbf{constants}, that is, no symbol with
a fixed value built in, the way $\mathrm{t}$ stands for plain truth and $\mathrm{f}$ for plain
falsehood in some versions of the logic. Fussner and Tedder work without them, and
so does this note. Adding $\mathrm{t}$ and $\mathrm{f}$ kills this example, and Section~7 shows
that no example sharing exactly one variable replaces it either, when ``follows
from'' is read as the plain test above. That rules out one route to an answer and
settles nothing else: \textbf{this note makes no claim either way about the property once
constants are allowed.}

Fussner and Tedder treat the question as open: they say in print that what was
already known is ``not sufficient to determine'' whether the property holds. Section~9 sets
out what this note does and does not claim.

One caveat belongs here. Fussner and Tedder never print the table. The answer above
is for the matrix printed by \'Swirydowicz, which Section~3 argues is the one they
mean.

\section{The question}

\textbf{Relevant logics} try to rule out arguments where premise and conclusion have
nothing to do with each other. \textbf{R} is the best known of them. An \textbf{extension} of R is
a logic with all of R's theorems and possibly more. An extension has the
\textbf{variable-sharing property} when it never proves $A \rightarrow B$ unless $A$ and $B$
share a variable. Exactly two extensions of R have that property and are as strong
as possible. One is the logic of the \emph{crystal lattice}, a six-element table.
The other is the logic of \emph{Belnap's matrix}, the eight-element table this note
is about. Fussner and Tedder call the second one M.

Section~1 gave the deductive interpolation property in words. Formally:

\begin{said}
Suppose the premises $\Gamma$ and the conclusion $\alpha$ share at least one
variable, and suppose $\alpha$ follows from $\Gamma$. Then there is a formula
$\delta$, built only from variables that appear in both $\Gamma$ and $\alpha$, such
that $\delta$ follows from $\Gamma$ and $\alpha$ follows from $\delta$.
\end{said}

\noindent
Fussner and Tedder prove that the crystal lattice logic has a stronger property,
which has the DIP as a special case. For the logic of Belnap's matrix they show that
stronger property fails. But they point out that this settles nothing about the DIP,
and they leave the DIP open.

To refute the DIP, one premise and one conclusion are enough: they must share a
variable, the conclusion must follow, and no interpolant may exist. Section~5 gives
such a pair.

\section{The matrix}

Fussner and Tedder never define the matrix, and never give its size. They write only
``Belnap's [2] model \textbf{M}'', citing Belnap's 1959 Yale dissertation. The tables below
are the ones printed by Kazimierz \'Swirydowicz in a 1995 research report, and the
last part of this section is the argument that his table is the one they mean. That
report is a scan with no searchable text, so every table it gives is reproduced here
and the
reader does not have to chase it.

\subsection{The elements and the order}

The eight elements are
\[ 0, \quad {\mathrm{a}}, \quad {\neg \mathrm{a}}, \quad {\mathrm{b}}, \quad {\neg \mathrm{b}}, \quad {\mathrm{a} \wedge \mathrm{b}}, \quad {\neg \mathrm{a} \vee \neg \mathrm{b}}, \quad 1. \]
The eight values are ordered, from $0$ at the bottom to $1$ at the top. The picture
below shows that order. A line means the lower value is below the upper one, and one
value is below another exactly when you can get from the first to the second by
going upward along the lines.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,ink]
\useasboundingbox (0,0) rectangle (92,44.5);
\draw[line width=0.65pt] (46.000,41.000) -- (13.000,28.400); % o0 -- na
\draw[line width=0.65pt] (46.000,41.000) -- (46.000,28.400); % o0 -- ab
\draw[line width=0.65pt] (46.000,41.000) -- (79.000,28.400); % o0 -- nb
\draw[line width=0.65pt] (13.000,28.400) -- (13.000,15.800); % na -- a
\draw[line width=0.65pt] (79.000,28.400) -- (79.000,15.800); % nb -- b
\draw[line width=0.65pt] (46.000,28.400) -- (13.000,15.800); % ab -- a
\draw[line width=0.65pt] (46.000,28.400) -- (79.000,15.800); % ab -- b
\draw[line width=0.65pt] (13.000,15.800) -- (46.000,3.200); % a -- o1
\draw[line width=0.65pt] (46.000,15.800) -- (46.000,3.200); % nab -- o1
\draw[line width=0.65pt] (79.000,15.800) -- (46.000,3.200); % b -- o1
% the two edges that cross another without joining it, each with a 2.2 mm gap at the crossing
\draw[line width=0.65pt] (13.000,28.400) -- (28.472,22.492); % na -- nab, lower part
\draw[line width=0.65pt] (30.528,21.708) -- (46.000,15.800); % upper part
\draw[line width=0.65pt] (79.000,28.400) -- (63.528,22.492); % nb -- nab, lower part
\draw[line width=0.65pt] (61.472,21.708) -- (46.000,15.800); % upper part
\path[fill=teal,rounded corners=2.840mm] (42.000,0.350) rectangle (50.000,6.050);
\node[inner sep=0pt,font=\footnotesize,text=white] at (46.000,3.200) {$1$};
\path[fill=teal,rounded corners=2.840mm] (9.000,12.950) rectangle (17.000,18.650);
\node[inner sep=0pt,font=\footnotesize,text=white] at (13.000,15.800) {$\mathrm{a}$};
\path[fill=white,draw=ink,line width=0.59pt,rounded corners=2.840mm] (37.750,12.950) rectangle (54.250,18.650);
\node[inner sep=0pt,font=\footnotesize] at (46.000,15.800) {$\neg \mathrm{a} \vee \neg \mathrm{b}$};
\path[fill=teal,rounded corners=2.840mm] (75.000,12.950) rectangle (83.000,18.650);
\node[inner sep=0pt,font=\footnotesize,text=white] at (79.000,15.800) {$\mathrm{b}$};
\path[fill=white,draw=ink,line width=0.59pt,rounded corners=2.840mm] (8.200,25.550) rectangle (17.800,31.250);
\node[inner sep=0pt,font=\footnotesize] at (13.000,28.400) {$\neg \mathrm{a}$};
\path[fill=teal,rounded corners=2.840mm] (40.000,25.550) rectangle (52.000,31.250);
\node[inner sep=0pt,font=\footnotesize,text=white] at (46.000,28.400) {$\mathrm{a} \wedge \mathrm{b}$};
\path[fill=white,draw=ink,line width=0.59pt,rounded corners=2.840mm] (74.200,25.550) rectangle (83.800,31.250);
\node[inner sep=0pt,font=\footnotesize] at (79.000,28.400) {$\neg \mathrm{b}$};
\path[fill=white,draw=ink,line width=0.59pt,rounded corners=2.840mm] (42.000,38.150) rectangle (50.000,43.850);
\node[inner sep=0pt,font=\footnotesize] at (46.000,41.000) {$0$};
\path[fill=teal,rounded corners=1.540mm] (0.000,0.450) rectangle (5.600,3.550);
\node[inner sep=0pt,anchor=mid west,text=muted,font=\sffamily\scriptsize] at (7.9,2.000) {designated};
\path[fill=white,draw=ink,line width=0.59pt,rounded corners=1.540mm] (0.000,4.650) rectangle (5.600,7.750);
\node[inner sep=0pt,anchor=mid west,text=muted,font=\sffamily\scriptsize] at (7.9,6.200) {not designated};
\end{tikzpicture}
\caption{The order on the eight elements. A line means the lower value is below the
upper one, and a gap marks a crossing that is not a join. Filled values are
the designated ones, that is, the four that count as true.}
\end{figure}

\noindent
The lines cross twice in the middle of the picture. A crossing is not a join:
${\neg \mathrm{a} \vee \neg \mathrm{b}}$ and ${\mathrm{a} \wedge \mathrm{b}}$ are drawn one above the other but no line connects them, and
neither is below the other. Going upward from ${\mathrm{a} \wedge \mathrm{b}}$ you reach ${\mathrm{a}}$, ${\mathrm{b}}$ and
$1$, and those three together with ${\mathrm{a} \wedge \mathrm{b}}$ are exactly the four values that count as
true.

In words: $0$ is at the bottom and $1$ at the top; the three elements directly above
$0$ are ${\neg \mathrm{a}}$, ${\mathrm{a} \wedge \mathrm{b}}$ and ${\neg \mathrm{b}}$; the three directly below $1$ are ${\mathrm{a}}$,
${\neg \mathrm{a} \vee \neg \mathrm{b}}$ and ${\mathrm{b}}$; ${\mathrm{a}}$ sits above ${\neg \mathrm{a}}$ and ${\mathrm{a} \wedge \mathrm{b}}$, ${\mathrm{b}}$ sits above
${\mathrm{a} \wedge \mathrm{b}}$ and ${\neg \mathrm{b}}$, and ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ sits above ${\neg \mathrm{a}}$ and ${\neg \mathrm{b}}$.

That order fixes two of the four operations. $\boldsymbol{x \wedge y}$ is the highest value
that is at or below both $x$ and $y$; $\boldsymbol{x \vee y}$ is the lowest value that is at
or above both. The other two, $\neg$ and $\rightarrow$, are given by the tables below.

\subsection{Negation}

Negation is printed for half the elements. The rest follow from $\neg \neg x = x$:

\begin{table}[H]
\centering\small\tightrules\setlength{\tabcolsep}{5pt}
\begin{tabular}{cI*{4}{c}I*{4}{c}}
\toprule
$x$ & $0$ & $\mathrm{a}$ & $\mathrm{b}$ & $\mathrm{a} \wedge \mathrm{b}$ & $\neg \mathrm{a}$ & $\neg \mathrm{b}$ & $\neg \mathrm{a} \vee \neg \mathrm{b}$ & $1$\\
\midrule
$\neg x$ & $1$ & $\neg \mathrm{a}$ & $\neg \mathrm{b}$ & $\neg \mathrm{a} \vee \neg \mathrm{b}$ & $\mathrm{a}$ & $\mathrm{b}$ & $\mathrm{a} \wedge \mathrm{b}$ & $0$\\
\bottomrule
\end{tabular}
\caption{Negation. The first four columns are the ones the source prints; the last four
follow from $\neg \neg x = x$.}
\end{table}

\subsection{Implication}

Rows give the if-part, columns the then-part:

\begin{table}[H]
\centering\small\tightrules\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{c<{\hspace{4pt}}I*{8}{>{\centering\arraybackslash}p{13.6mm}}}
\toprule
$\rightarrow$ & $0$ & $\mathrm{a}$ & $\neg \mathrm{a}$ & $\mathrm{b}$ & $\neg \mathrm{b}$ & $\mathrm{a} \wedge \mathrm{b}$ & $\neg \mathrm{a} \vee \neg \mathrm{b}$ & $1$\\
\midrule
$0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$\\
$\mathrm{a}$ & $0$ & $\mathrm{a}$ & $\neg \mathrm{a}$ & $0$ & $0$ & $0$ & $\neg \mathrm{a}$ & $1$\\
$\neg \mathrm{a}$ & $0$ & $\mathrm{a}$ & $\mathrm{a}$ & $0$ & $0$ & $0$ & $\mathrm{a}$ & $1$\\
$\mathrm{b}$ & $0$ & $0$ & $0$ & $\mathrm{b}$ & $\neg \mathrm{b}$ & $0$ & $\neg \mathrm{b}$ & $1$\\
$\neg \mathrm{b}$ & $0$ & $0$ & $0$ & $\mathrm{b}$ & $\mathrm{b}$ & $0$ & $\mathrm{b}$ & $1$\\
$\mathrm{a} \wedge \mathrm{b}$ & $0$ & $\mathrm{a}$ & $\neg \mathrm{a}$ & $\mathrm{b}$ & $\neg \mathrm{b}$ & $\mathrm{a} \wedge \mathrm{b}$ & $\neg \mathrm{a} \vee \neg \mathrm{b}$ & $1$\\
$\neg \mathrm{a} \vee \neg \mathrm{b}$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $\mathrm{a} \wedge \mathrm{b}$ & $1$\\
$1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\caption{Implication. The row gives the if-part and the column the then-part. Throughout,
$u \rightarrow v$ is designated exactly when $u$ is at or below $v$.}
\end{table}

\subsection{Designated values}

\'Swirydowicz defines the matrix with designated set $\{{\mathrm{a}}, {\mathrm{b}}, {\mathrm{a} \wedge \mathrm{b}}, 1\}$.
\textbf{Designated} is the formal word for ``counts as true''; the two mean the same thing
throughout this note. These are exactly the elements at or above ${\mathrm{a} \wedge \mathrm{b}}$. They are
also exactly the elements $x$ with $(x \rightarrow x) \leq x$. That second description
matters because the language has no constant naming truth, so the designated set
cannot be picked out by a symbol. \'Swirydowicz fixes it from the values
$x \rightarrow x$ instead, and the appendix gives that argument.

One fact about the table is used throughout: \textbf{\boldmath $u \rightarrow v$ is designated exactly
when $u$ is at or below $v$}, written $u \leq v$. That is part of \'Swirydowicz's
Theorem~2, which he credits to Dziobiak and Maksimova. It was checked on all 64
entries.

\subsection{Fusion}

One abbreviation is needed. \textbf{Fusion}, written $p \cdot q$, is short for
$\neg (p \rightarrow \neg q)$. It behaves like multiplication, with ${\mathrm{a} \wedge \mathrm{b}}$ as its unit
and $0$ absorbing everything. Call an element \textbf{idempotent} when it is its own
square, $x \cdot x = x$. The single fact that carries Section~6 is:

\begin{said}
\textbf{\boldmath ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ is the only element of the matrix that is not idempotent.} Its square
is $1$.
\end{said}

\subsection{Why this is the right table}

For the fact that there are exactly two strongest logics of this kind, Fussner and
Tedder send the reader to a 1999 paper by \'Swirydowicz. The source used here is the
preprint of that paper: \'Swirydowicz, \emph{There exist exactly two maximal strictly
relevant extensions of the relevant logic R}, ILLC Research Report LP-95-03,
University of Amsterdam, March 1995.

Five points support the identification. The first two carry the weight. The third is
a consistency check, the fourth comes from the computations rather than from the
paper, and the fifth from the independent review.

\begin{itemize}
\item Its Section~2 is headed \textbf{\boldmath ``The Belnap matrix $\mathrm{M}_8$''}. It prints the
implication table in full, negation for four of the eight elements (the rest
follow from $\neg \neg x = x$), and the order as a diagram. Of that matrix the text
says: ``it is just the matrix presented by N. Belnap in [60]''.
\item Its Theorem~16 reads: ``Let L be an extension of the relevant logic R. Then the
relevance principle holds for L if and only if L is either a sublogic of the logic
determined by $\mathrm{M}_6$ or a sublogic of the logic determined by
$\mathrm{M}_8$.'' That is the fact about exactly two strongest extensions that
Fussner and Tedder cite this paper for, and $\mathrm{M}_8$ is the eight-element
half of it.
\item Fussner and Tedder also say that the variety generated by their matrix lacks the
congruence extension property. $\mathrm{M}_8$ does lack it: $\mathrm{M}_8$ itself
has only the two trivial congruences, but its four-element subalgebra
$\{0, {\mathrm{a}}, {\neg \mathrm{a}}, 1\}$ has a third, which collapses ${\mathrm{a}}$ with ${\neg \mathrm{a}}$. A
congruence on a subalgebra that cannot extend to the whole is exactly what that
failure means.
\item Rebuilt independently as an algebra of relations on the rational numbers, the
matrix has exactly two isomorphisms onto the printed table. Section~8 gives that
check and the other rebuilds.
\item The independent reviewer of Section~9 went one step further than anything done
here. It rebuilt the algebra from Kramer and Maddux's relational representation
and compared it with the tables Belnap himself printed in 1960, on page~145 of
that paper. Every operation and every designated value agreed. The 1960 paper was
not obtained here, so that comparison rests on the reviewer's reading, not on ours.
\end{itemize}

\noindent
The two papers cite \textbf{different} works of Belnap's. Fussner and Tedder cite the 1959
dissertation. The only work by Belnap alone in \'Swirydowicz's reference list is
\emph{Entailment and Relevance}, Journal of Symbolic Logic 25 (1960), 144--146. That
is his ``[60]''. The list also carries Anderson and Belnap's \emph{Entailment},
vol. 1, 1975. None of those three was obtained here, though the independent reviewer
of Section~9 did read the 1960 one. There is a second gap. Fussner and Tedder cite the
1999 journal version of \'Swirydowicz's paper, and only the 1995 preprint was read
here, so the identification assumes the two print the same matrix.

\section{What ``follows from'' means here}

A \textbf{valuation} gives each variable one of the eight values; the tables then give the
whole formula a value. There are two tests for ``$\alpha$ follows from $\sigma$'', and
this section sets out both. The plain one is the table test of Section~1: every
valuation making $\sigma$ count as true makes $\alpha$ count as true. The strict one
is the logic's own: $\alpha$ can be derived from $\sigma$ by the logic's rules. The
strict test is the harder to pass, so a proof that uses it also settles the plain
one. Section~6.1 passes the strict test. Section~6.2 rules out every candidate
interpolant using only what the plain test gives, so it rules them out on either
test.

Formulas are built from variables using $\wedge$, $\vee$, $\neg$ and $\rightarrow$. The
language has no constants, so every formula contains at least one variable. A
formula is \textbf{valid} when it counts as true under every valuation.

\'Swirydowicz sets out R with thirteen axiom schemes, A1 to A13, and exactly two rules:

\begin{itemize}
\item \textbf{modus ponens}: from $A$ and $A \rightarrow B$, infer $B$;
\item \textbf{adjunction}: from $A$ and $B$, infer $A \wedge B$.
\end{itemize}

\noindent
The logic of the matrix is the extension of R whose theorems are the valid formulas.
Write $\Gamma \vdash \alpha$ for ``$\alpha$ can be derived by those two rules from the
premises in $\Gamma$ together with the theorems of the logic, that is, the valid
formulas''. The proof below uses only three facts about $\vdash$:

\begin{enumerate}
\item every valid formula is a theorem;
\item modus ponens and adjunction are available as rules;
\item if $\Gamma \vdash \alpha$, then every valuation making all of $\Gamma$ count as true
makes $\alpha$ count as true.
\end{enumerate}

\noindent
On the definition just given, fact 1 holds because that is what the logic is. Fact 3
holds because every axiom is valid and neither rule can lead from values that count
as true to one that does not. Both halves of fact 3 were checked. A1 to A13 count as
true under all 512 valuations of their three letters, and the two rules were checked
across all 64 pairs of values.

Fussner and Tedder come at the same logic from the algebra side rather than from
axioms and rules, and the two descriptions give the same theorems, so nothing in
Sections~5 and 6 depends on the choice. The appendix gives the reason for that, and
also shows why the four values that count as true are not a free choice.

\section{The theorem}

Let $p \cdot q$ abbreviate $\neg (p \rightarrow \neg q)$, as in Section~3. Take as the
\textbf{premise}
\[ \sigma = x \cdot (y \wedge \neg y) \]
and as the \textbf{conclusion}
\[ \alpha = ((y \wedge z) \cdot (y \wedge z)) \rightarrow (y \wedge z) \]
The variable $y$ appears in both. The variable $x$ appears only in $\sigma$, and $z$
only in $\alpha$. So an interpolant would have to be a formula in $y$ alone.

\subsection{The idea, in terms of the table}

$\sigma$ can count as true only when $y \wedge \neg y$ is something other than $0$. That
happens for exactly four of the eight values: ${\mathrm{a}}$, ${\neg \mathrm{a}}$, ${\mathrm{b}}$ and ${\neg \mathrm{b}}$.

$\alpha$ says that the square of $y \wedge z$ implies $y \wedge z$ back. When $y \wedge z$ is
one of the seven idempotent elements, squaring changes nothing and $\alpha$ counts as
true. The one exception is ${\neg \mathrm{a} \vee \neg \mathrm{b}}$, whose square is $1$: there $\alpha$ becomes
$1 \rightarrow ({\neg \mathrm{a} \vee \neg \mathrm{b}})$, which is $0$. So $\alpha$ fails exactly when
$y \wedge z = {\neg \mathrm{a} \vee \neg \mathrm{b}}$. For that, $y$ itself has to be ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ or $1$.

Those two sets of values share no member, which is why $\alpha$ follows from $\sigma$.
An interpolant would have to count all four of ${\mathrm{a}}$, ${\neg \mathrm{a}}$, ${\mathrm{b}}$ and ${\neg \mathrm{b}}$
as true, and not count $1$ as true. It cannot, because ${\mathrm{a}}$ and $1$ look alike
from inside the language. Each of the pairs $\{{\mathrm{a}}, {\neg \mathrm{a}}\}$, $\{{\mathrm{b}}, {\neg \mathrm{b}}\}$ and
$\{0, 1\}$ is closed under all four operations. All three are copies of the same
two-element matrix, with ${\mathrm{a}}$, ${\mathrm{b}}$ and $1$ in matching positions and all three
counting as true. A formula in $y$ alone cannot tell them apart.

\subsection{The statement}

\begin{plaintheorem}
$\sigma$ and $\alpha$ share exactly the variable $y$. In the constant-free language
$\sigma \vdash \alpha$, yet no formula $\delta$ built from $y$ alone satisfies both
$\sigma \vdash \delta$ and $\delta \vdash \alpha$. So the logic of Belnap's eight-element
matrix, in the constant-free language, does not have the deductive interpolation
property.
\end{plaintheorem}

\noindent
In plain words: $\alpha$ really does follow from $\sigma$, the only vocabulary the two
share is the single variable $y$, and yet nothing you can write using $y$ alone sits
in the middle.

\textbf{Constant-free} means the language has no fixed symbols $\mathrm{t}$ and $\mathrm{f}$ for truth
and falsehood, only variables. Add those two symbols and this example stops working,
for the reason Section~7 gives.

\section{The proof}

Section~5 showed that the values making $\sigma$ count as true and the values making
$\alpha$ fail do not overlap. That is the idea behind the proof, but it is not yet
the proof. The logic's own test for ``$\alpha$ follows from $\sigma$'' is a derivation
by its two rules, modus ponens and adjunction, from $\sigma$ together with the
theorems of the logic. Section~6.1 supplies that derivation. Section~6.2 then rules
out every candidate interpolant.

\subsection{\texorpdfstring{$\alpha$}{alpha} follows from \texorpdfstring{$\sigma$}{sigma}}

Write $w$ for $y \wedge z$. Consider the single formula
\[ \varphi = [ \sigma \wedge (w \rightarrow w) ] \rightarrow \alpha . \]
\textbf{\boldmath Claim: $\varphi$ is valid.} Fix a valuation and split on the value of $w$.

\emph{Case 1: $w$ is not ${\neg \mathrm{a} \vee \neg \mathrm{b}}$.} Then $w$ is its own square,
$w \cdot w = w$, so $\alpha$ is just $w \rightarrow w$. The if-part of $\varphi$ is an ``and''
of two parts, one of them $w \rightarrow w$, so the if-part is at or below
$w \rightarrow w$, which here is $\alpha$. An implication counts as true when its if-part
is at or below its then-part. So $\varphi$ counts as true.

\emph{Case 2: $w = {\neg \mathrm{a} \vee \neg \mathrm{b}}$.} Then ${\neg \mathrm{a} \vee \neg \mathrm{b}} \leq y$, so $y$ is ${\neg \mathrm{a} \vee \neg \mathrm{b}}$ or $1$. Either
way $y \wedge \neg y = 0$. Fusion with $0$ gives $0$, so $\sigma = 0$. The if-part of
$\varphi$ is then $0$, which is below everything, so again $\varphi$ counts as true.\qedbox

A computer check of every case agrees: $\varphi$ counts as true under all $8^3 = 512$
valuations, with zero exceptions.

\textbf{\boldmath Why $\varphi$ has that extra conjunct.} The obvious thing to try is
$\sigma \rightarrow \alpha$, and it does not work: it fails at 92 of the 512 valuations.
In this logic ``$\alpha$ follows from $\sigma$'' does not reduce to ``$\sigma \rightarrow \alpha$ is a theorem''. The standard way round it is to hang one harmless extra
premise, of the form $A \rightarrow A$, on the front, and here a single one, taken at
$w$, is enough. Hanging $y \rightarrow y$ and $z \rightarrow z$ on instead also works, but
then both are needed:

\begin{table}[H]
\centering\small
\begin{tabular}{lr}
\toprule
formula tested & not designated, out of 512\\
\midrule
$\sigma \rightarrow \alpha$ & 92\\
$[\sigma \wedge (y \rightarrow y)] \rightarrow \alpha$ & 28\\
$[\sigma \wedge (z \rightarrow z)] \rightarrow \alpha$ & 24\\
$[\sigma \wedge (y \rightarrow y) \wedge (z \rightarrow z)] \rightarrow \alpha$ & \textbf{0}\\
$[\sigma \wedge ((y \wedge z) \rightarrow (y \wedge z))] \rightarrow \alpha$ & \textbf{0}\\
\bottomrule
\end{tabular}
\caption{Why $\varphi$ carries the extra conjunct. For each formula, the number of the 512
valuations at which it is not designated.}
\end{table}

\noindent
Since $\varphi$ is valid, fact 1 makes it a theorem, and the derivation runs:

\par\medskip\noindent\hspace*{1em}\begin{tabular}{@{}r@{\hspace{10pt}}l@{\hspace{16pt}}l@{}}
1. & $\sigma$ & premise\\
2. & $(y \wedge z) \rightarrow (y \wedge z)$ & axiom A1, which is $A \rightarrow A$\\
3. & $\sigma \wedge ((y \wedge z) \rightarrow (y \wedge z))$ & from 1 and 2, adjunction\\
4. & $\varphi$ & theorem\\
5. & $\alpha$ & from 3 and 4, modus ponens\\
\end{tabular}\par\medskip

\noindent
So $\sigma \vdash \alpha$.

$\sigma$ counts as true under 128 of the 512 valuations. Every one of those makes
$\alpha$ count as true too.

\subsection{No interpolant exists}

Suppose $\delta$ is a formula with $y$ as its only variable, and suppose
$\sigma \vdash \delta$. Since $y$ is $\delta$'s only variable, write \textbf{\boldmath $\delta ({\mathrm{a}})$} for
the value $\delta$ takes when $y$ is given the value ${\mathrm{a}}$, and likewise
$\delta (1)$ for its value when $y$ is given the value $1$.

\textbf{\boldmath Step 1. $\delta$ must count ${\mathrm{a}}$ as true.} Take the valuation $x = {\mathrm{b}}$,
$y = {\mathrm{a}}$. Then $y \wedge \neg y = {\mathrm{a}} \wedge {\neg \mathrm{a}} = {\neg \mathrm{a}}$, and
$\sigma = {\mathrm{b}} \cdot {\neg \mathrm{a}} = 1$, which counts as true. By fact 3, $\delta ({\mathrm{a}})$
counts as true.

\textbf{\boldmath Step 2. Then $\delta$ must count $1$ as true too.} The smallest set containing
${\mathrm{a}}$ that the four operations never lead out of is $\{{\mathrm{a}}, {\neg \mathrm{a}}\}$; the smallest
such set containing $1$ is $\{0, 1\}$. The map
\[ h({\mathrm{a}}) = 1, \quad h({\neg \mathrm{a}}) = 0 \]
matches them up. It respects $\wedge$, $\vee$, $\neg$, $\rightarrow$ and fusion. It also sends
values that count as true to values that count as true, and the others to the
others, since ${\mathrm{a}}$ and $1$ count as true while ${\neg \mathrm{a}}$ and $0$ do not. And
$\delta$ is built only from the four operations, so
$h(\delta ({\mathrm{a}})) = \delta (h({\mathrm{a}})) = \delta (1)$. That makes $\delta (1)$ count as true.

\textbf{\boldmath Step 3. That kills $\delta \vdash \alpha$.} Take the valuation $y = 1$,
$z = {\neg \mathrm{a} \vee \neg \mathrm{b}}$. Then $y \wedge z = {\neg \mathrm{a} \vee \neg \mathrm{b}}$, whose square is $1$, so
$\alpha = 1 \rightarrow ({\neg \mathrm{a} \vee \neg \mathrm{b}}) = 0$, which does not count as true. But $\delta (1)$
counts as true by Step 2. By fact 3, $\delta \vdash \alpha$ is impossible.

So no $\delta$ in $y$ alone can do both jobs, and the DIP fails.\qedbox

\subsection{The same conclusion, checked for every formula in \texorpdfstring{$y$}{y}}

Step 2 turns on a single map, so it is worth confirming that nothing was missed.
There are infinitely many formulas in the one variable $y$, but only finitely many
\emph{functions} they define on an eight-element table, and those can be listed in
full.

Enumerate by depth: start with $y$, then close under $\neg$, $\wedge$, $\vee$ and
$\rightarrow$. The count of distinct functions goes 1, 3, 14, 40, 64 at depths 0 through
4, and depth 5 adds nothing. A round that applies every operation to every pair and
adds nothing has closed the set. So \textbf{there are exactly 64 one-variable term
functions}. They fall into \textbf{16 distinct designated sets}, that is, 16 possible
answers to ``which values of $y$ does this formula count as true at?''.

Now compare the two sets that matter:

\begin{itemize}
\item \textbf{\boldmath $S$} = the values of $y$ at which $\sigma$ can count as true
$= \{{\mathrm{a}}, {\neg \mathrm{a}}, {\mathrm{b}}, {\neg \mathrm{b}}\}$.
\item \textbf{\boldmath $T$} = the values of $y$ at which $\alpha$ counts as true for \emph{every} $z$ =
everything except $\{{\neg \mathrm{a} \vee \neg \mathrm{b}}, 1\}$.
\end{itemize}

\noindent
If $\sigma \vdash \delta$ then $S$ is inside $\delta$'s designated set, and if
$\delta \vdash \alpha$ then $\delta$'s designated set is inside $T$; both follow from
fact 3. So an interpolant needs a designated set $D$ with
$S \subseteq D \subseteq T$. Among the 16 available sets, the smallest one
containing $S$ is $S \cup \{0, 1\}$, and it contains $1$, which $T$ excludes. \textbf{No set
lies in between.} This is a complete check over all formulas in $y$, not a sample,
and it matches the hand argument exactly: counting ${\mathrm{a}}$ as true forces counting
$1$ as true.

($S$ is inside $T$, as it must be, since $\alpha$ follows from $\sigma$. The same
enumeration was also run over the smaller tables built from this one by taking a
part and then merging values. There are twenty of them, and most are far too small
to carry 64 anything: the two-value ones manage four term functions each. Run over
all twenty at once, as a single domain of 53 values, the enumeration gives the same
64 and the same 16. Those smaller tables are where the algebraic reading of Section~4 locates the building
blocks of this logic, so the check speaks to that reading too. The main argument
does not rely on it.)

\section{Why ``constant-free'' is in the theorem}

Add fixed symbols $\mathrm{t}$ and $\mathrm{f}$ to the language and the example of Section~5 stops
being one: an interpolant for it exists. More than that, when ``follows from'' is read
as the plain table test, no premise and conclusion sharing exactly one variable can
refute the DIP there at all. That rules out one route to a refutation, and nothing
more.

\textbf{What constants change.} A constant is a symbol with a fixed value built into the
language, so a formula can name a particular value outright instead of having to
reach it through a variable. That is what breaks Step 2 of Section~6.2. The force of
Step 2 was that ${\mathrm{a}}$ and $1$ look alike from inside the language. The only way to
say anything about $y$ was through the four operations, and the pair
$\{{\mathrm{a}}, {\neg \mathrm{a}}\}$ is a world those operations never lead out of. But $\mathrm{t}$, whose
value in this matrix is ${\mathrm{a} \wedge \mathrm{b}}$, is not in that pair. Once $\mathrm{t}$ is part of the
language, $\{{\mathrm{a}}, {\neg \mathrm{a}}\}$ is no longer closed under everything the language can
write. The matching $h({\mathrm{a}}) = 1$, $h({\neg \mathrm{a}}) = 0$ no longer turns the value of a
formula at ${\mathrm{a}}$ into the value of the same formula at $1$, which is the one thing
Step 2 needed from it.

\textbf{\boldmath But isn't $y \vee \neg y$ always true?} It is: whatever value $y$ takes, $y \vee \neg y$
counts as true. That invites the thought that a constant could be built out of
variables after all, so the restriction would be empty. It cannot, and the reason is
that a constant has to name \textbf{one fixed value}, not merely a value that always counts
as true. The value of $y \vee \neg y$ moves: it is $1$ at some readings of $y$, ${\mathrm{a}}$
at others and ${\mathrm{b}}$ at others. So it is not $\mathrm{t}$, whose value is always ${\mathrm{a} \wedge \mathrm{b}}$.
Nor is anything else: in this matrix no formula built from variables alone is
constant. There are exactly 64 things a formula in $y$ can compute, as Section~6.3
found, and not one of them gives the same value at all eight inputs. Substituting a
single variable for all the variables of a constant formula would turn it into a
constant one-variable formula, so there are none in any number of variables either.

\textbf{The interpolant that appears.} Add the constants \textbf{\boldmath $\mathrm{t}$} and \textbf{\boldmath $\mathrm{f}$}, with
$\mathrm{t} = {\mathrm{a} \wedge \mathrm{b}}$ and $\mathrm{f} = \neg \mathrm{t} = {\neg \mathrm{a} \vee \neg \mathrm{b}}$. Those are not the top and bottom of the
order, which may be a surprise. $\mathrm{t}$ has to be the unit for fusion, the value that
leaves the others alone when it is multiplied in, and in this matrix that value is
${\mathrm{a} \wedge \mathrm{b}}$. It is the least of the four values that count as true. $\mathrm{f}$ is then
whatever $\mathrm{t}$ negates to, which is ${\neg \mathrm{a} \vee \neg \mathrm{b}}$. And $\mathrm{f}$ is the one element that is
not its own square, so \textbf{\boldmath $\mathrm{f} \cdot \mathrm{f} = 1$}. Put
\textbf{\boldmath $\delta = (\mathrm{f} \cdot \mathrm{f}) \cdot (y \wedge \neg y)$}. Fusion by $1$ gives $1$ unless
the other side is $0$, so this $\delta$ counts as true at exactly ${\mathrm{a}}$, ${\neg \mathrm{a}}$,
${\mathrm{b}}$ and ${\neg \mathrm{b}}$, which is exactly the set $S$ of Section~6.3. So $\delta$ follows
from $\sigma$ and $\alpha$ follows from $\delta$: $\delta$ is an interpolant. That was
checked on the table, with no counterexample to either half, and also in every
quotient of every subalgebra containing $\mathrm{t}$, which covers the algebraic side as
well.

\textbf{The wider claim, step by step.} Read ``follows from'' as the plain test of Section~1.

With $\mathrm{t}$ and $\mathrm{f}$ in the language, you can write a formula that is worth $1$ when
its input counts as true and $0$ when it does not. From that one comes a second,
worth $1$ when two inputs are equal and $0$ when they differ. Together they let you
ask, inside a formula, whether a value is one particular value.

Next, how much the language can distinguish. There are exactly two ways of
relabelling the matrix that keep every operation the same: leaving it alone, and
swapping ${\mathrm{a}}$ with ${\mathrm{b}}$ and ${\neg \mathrm{a}}$ with ${\neg \mathrm{b}}$ at the same time. So the eight
values fall into six groups that those two relabellings never carry outside. Call a
set of values \textbf{even-handed} when it holds ${\mathrm{b}}$ exactly if it holds ${\mathrm{a}}$, and
${\neg \mathrm{b}}$ exactly if it holds ${\neg \mathrm{a}}$. There are 64 such sets, and the two formulas
above build, for each one, a formula in $y$ that counts exactly that set as true.

Now take any premise and conclusion sharing exactly one variable, $y$, with the
conclusion following from the premise. Let $S$ be the set of values of $y$ at which
the premise can count as true. $S$ is even-handed, because a relabelling that fixes
the language carries each way of making the premise true to another. So some formula
in $y$ counts exactly $S$ as true, and that formula is an interpolant: it follows
from the premise because $S$ is where the premise lives, and it gives the conclusion
because the conclusion holds everywhere in $S$.

So in the language with $\mathrm{t}$ and $\mathrm{f}$, with ``follows from'' read as the plain test,
\textbf{no premise and conclusion sharing exactly one variable can refute the DIP for this
matrix.} Both qualifiers matter: exactly one shared variable, and the plain test
rather than the logic's stricter one. That claim was checked here on the table, and
only on the table. Pairs sharing two or more variables were not examined at all, and
nothing here was checked against the strict test.

So this note makes no claim either way about the DIP for the language with
constants. Showing that this example dies, and that no one-variable example replaces
it, is not the same as showing the property holds there.

Fussner and Tedder are explicit that they work without constants. Their main
argument starts from the fact that R ``(without constants)'' has the variety of
relevant algebras as its algebraic semantics, on printed page~4 of their paper. The
subalgebras of the crystal lattice they list include ones with no $\mathrm{t}$ in them at
all. \'Swirydowicz likewise builds formulas from ``\mbox{$\rightarrow$ (implication)},
\mbox{$\wedge$ (conjunction)}, \mbox{$\vee$ (disjunction)} and \mbox{$\neg$ (negation)}'' and
nothing else.
Constant-free is their language, so the question answered here is their question.

There is a second, quieter way the restriction matters. The DIP lets the interpolant
use \emph{at most} the shared variables. With constants it could use none at all.
Without them, every formula contains a variable, so an interpolant really must be a
formula in $y$, which is what Section~6.3 searched.

\section{What was computed, and the controls}

This section is a record for anyone checking the work. The result does not depend on
reading it.

The finite claims above were checked by exact computation on the eight-element
tables. No floating-point arithmetic, no search heuristics. Those claims are the
tables themselves, the fact that the conclusion follows from the premise, the
enumeration of one-variable formulas, the constants argument and the congruence
fact. Two things here are not computations. One is the identification of the matrix
in Section~3. The other is the bridge between the two readings, which the appendix
gives.

Several independent builds of the matrix were compared.

\begin{itemize}
\item One agent built it as the complex algebra of the point algebra, following Maddux.
\item A second built it as the eight unions of the relations $<$, $=$ and $>$ on the
rational numbers, following Kramer and Maddux, with implication as the residual of
relational composition. These two agree on all 264 table entries, covering
negation, meet, join, fusion and implication, and on the designated set and the
unit. That comparison ran against a hand transcription of the first build's
definitions, not against its code. The transcription sits at the top of that
comparison script, which is in the private working folder named in Section~10, not
in the public release.
\item A third build came from the Routley--Meyer ternary frame on three worlds (Maddux,
Table~6), taking all eight subsets of the frame as values. In it, implication read
off the frame agrees with $\neg (X \cdot \neg Y)$ in all 64 cells. That check is an
assertion inside the function \texttt{belnap\_RM()} of \nolinkurl{scratch/interp/code/dipcheck.py},
which is again in the private working folder, not in the public release.
\item The relations build was then compared with the tables printed in LP-95-03: there
are exactly two isomorphisms onto the rebuilt matrix, and zero mismatches among the
64 implication entries. Every De Morgan monoid axiom holds on all 512 triples.
\item A further pass was written for this note directly from the printed tables. It
imports no code from the earlier builds. But it was written with them in view, and
its helper routines resemble theirs. It redid the source quotation, both halves of
the proof, the one-variable enumeration, the fact that no formula in one variable
is constant, the constants argument of Section~7 and the congruence fact of
Section~3. It did not redo the 264-entry comparison or the isomorphism count.
\end{itemize}

\noindent
As a sanity check on the search method, the same interpolation test was run on three
other tables. $\mathrm{Z}_3$ and $\mathrm{Z}_4$ are the three- and four-element
Sugihara chains. Premises and conclusions ranged over all two-variable formulas up
to depth 2 and depth 3. The count below is of distinct \emph{pairs of designated
regions} that entail without an interpolant, not of raw formula pairs. For each pair
counted, the interpolant search covers every case, so the count is exact. Only the
supply of pairs is bounded.

\begin{table}[H]
\centering\small
\begin{tabular}{llrr}
\toprule
 & & \multicolumn{2}{c}{failures}\\
\multirow{-2}{*}{table} & \multirow{-2}{*}{status} & at depth 2 & at depth 3\\
\midrule
crystal lattice & DIP holds --- Fussner and Tedder's theorem & 0 & 0\\
$\mathrm{Z}_3$ & expected to hold & 0 & 0\\
$\mathrm{Z}_4$ & expected to fail & 18 & 163\\
Belnap's matrix & at issue & 13 & 8095\\
\bottomrule
\end{tabular}
\caption{The same interpolation test on three other tables, as a control, with Belnap's
matrix in the last row. The count is of distinct pairs of designated regions
that entail without an interpolant, not of raw formula pairs.}
\end{table}

\noindent
The method gives the expected answer on all three controls. Three cautions. The zero
counts come from bounded searches, not proofs: they say ``nothing found this far
down'', not ``nothing exists''. Of the three, only the crystal lattice has its status
settled here, by Fussner and Tedder's theorem; the $\mathrm{Z}_3$ and $\mathrm{Z}_4$
labels are expectations recorded in the supporting report and were not re-derived.
And nothing in the theorem depends on this table at all: the result rests on one
explicit example, checked by hand and then over every formula in one variable.

One error caught along the way is recorded in the fixed set of files given to the
reviewer. An agent's first table for the crystal lattice had a wrong entry. Its own
consistency check rejected that table before any control number was written down.

\section{Status, and what is not claimed}

\textbf{Who did the work.} The proofs here were produced and verified by AI agents working
in the Math is Hard project, under human direction. That covers the example, both
halves of the argument, the enumeration, the controls and the independent rebuilds
of the matrix.

\textbf{No Lean proof.} There is no machine-checked formalization. The finite facts are
decidable and would formalize easily on their own. What is missing is the
surrounding theory. On the algebraic reading that theory is the algebraic semantics
of constant-free R, which is not in Mathlib. On the proof-theoretic reading it is
R's axioms and rules, which are not there either. A full formal proof would mean
building one of them first. Not attempted.

\textbf{The independent review passed.} A separate reasoning model, GPT-6.3 Astra at
maximum effort, reconstructed the argument from a fixed packet of the evidence files
and reported no mathematical gap. It checked all 51 evidence files by checksum before
and after. It also supplied the shorter padding used in Section~6.1, in place of a
longer one found first, and it read Belnap's 1960 tables, which were not obtained
here. The chat is kept as the record of that review. It is private to the author and opens
only in the tool that made it, so the identifier below is given for the record and is
not a link a reader can follow:

\hspace*{1.2em}\mbox{\nolinkurl{codex://threads/01a2a6aa-32e3-7971-a439-0d381201afa5}}.

\textbf{Priority not fully established.} The check for prior work is incomplete. Searched:
three later arXiv papers by Fussner, downloaded and keyword-searched, with nothing
later found by Tedder; the math.LO and cs.LO monthly listings for October, November
and December 2026; Zenodo; GitHub; and this project's own records. The independent
reviewer added an OpenAlex lookup, which shows a single citation of the paper, and
that one is about Craig interpolation in a different logic. Not searched: Semantic
Scholar, which was rate-limited throughout, and the arXiv listings between the
November 2025 preprint and the September 2026 publication. The authors were emailed
on December 24, 2026, asking whether the answer is already known and whether the
matrix used here is the one they meant; they had not replied when this version was
finished, and a follow-up is planned if there is no reply. That is the one check
that could settle the question, and it is outstanding rather than unattempted.
\textbf{We found no prior record of an answer}, which is not the same as establishing that
there is none.

\textbf{Two limits on the claim.} The theorem is about the language without constants. With
$\mathrm{t}$ and $\mathrm{f}$ allowed, this note says nothing either way, as Section~7 explains.
And the theorem is about the table \'Swirydowicz printed; Section~3 argues at length
that it is the one Fussner and Tedder mean, but they never print a table themselves.

\textbf{The size of the claim.} This is a short argument by standard methods plus one
explicit example. It is not a deep result, and the methods are not new. As far as
the incomplete search above shows, the example and the answer are. A short answer is
still an answer to a question that was asked in print.

\section{Sources}

\begin{enumerate}
\item W. Fussner and A. Tedder, \emph{Revisiting Interpolation in Relevant Logics},
Bulletin of the Section of Logic, Early View, 10 pp., DOI
10.18778/0138-0680.2026.21. Received December 17, 2025; revised June 19, 2026;
accepted August 30, 2026; published online September 9, 2026. Preprint: arXiv
2511.22495. The Maehara interpolation property, of which the DIP is the
$\Sigma = \varnothing$ case, is stated on printed page~3. Constant-free R is specified
on printed page~4. The open question is the last sentence of Section~4, ``Closing
Remarks'', on printed page~8.
\item K. \'Swirydowicz, \emph{There exist exactly two maximal strictly relevant extensions
of the relevant logic R}, ILLC Research Report LP-95-03, Institute for Logic,
Language and Computation, University of Amsterdam, March 1995. Section~1 gives the
language, the axioms A1 to A13, Lemma~1, Theorem~2 and Lemma~4; Section~2, ``The
Belnap matrix $\mathrm{M}_8$'', gives the tables reproduced in Section~3 above, on
printed page~4; Theorem~16 is on printed page~21. Published version: Journal of
Symbolic Logic 64(3) (1999), 1125--1154.
\item N. D. Belnap, Jr., \emph{Entailment and Relevance}, Journal of Symbolic Logic 25
(1960), 144--146. \'Swirydowicz's ``[60]'', the source he names for the matrix; the
tables are on page~145. Not obtained here. Read by the independent reviewer of
Section~9.
\item N. D. Belnap, Jr., \emph{The Formalization of Entailment}, Ph.D. thesis, Yale
University, 1959. The work Fussner and Tedder cite. Not consulted directly.
\item J. M. Font and G. Rodr\'iguez, \emph{Note on algebraic models for relevance logic},
Zeitschrift f\"ur mathematische Logik und Grundlagen der Mathematik 36 (1990),
535--540. The algebraic bridge for constant-free R, cited by both papers above.
Not consulted directly.
\item R. L. Kramer and R. D. Maddux, \emph{Relation algebras of Sugihara, Belnap, Meyer,
and Church}, arXiv:1901.01555; Journal of Logical and Algebraic Methods in
Programming 117 (2020), art. 100604. Presents Belnap's matrix as an algebra of
binary relations on the rationals; used for one of the independent rebuilds.
\item R. D. Maddux, \emph{Tarski's relevance logic}, arXiv:1901.06567. Used for the
complex-algebra rebuild and for the Routley--Meyer frame.
\end{enumerate}

\smallskip
\noindent
\textbf{Supporting files.} Two sets of scripts are public, in the GitHub release at

\hspace*{1.2em}{\raggedright\url{https://github.com/ajghergich/math-is-hard/tree/main/results/belnap-m8-interpolation}\par}

which also holds this note and the instructions for rerunning both checks. The rest
stay in a private working folder. All the names below are that folder's or the
release's; none of them is a link.

Public, in the release:

\begin{itemize}
\item \nolinkurl{verify/verify*.py} --- the nine-script pass written from the printed tables for
this note. In the working folder these are \nolinkurl{scratch/interp-writeup/verify*.py}.
\item \nolinkurl{review/verify.py} --- the independent reviewer's own verifier, written separately
from ours.
\end{itemize}

\noindent
Not public, and named here so the record is complete:

\begin{itemize}
\item \nolinkurl{deep/interp/REPORT.md} --- the first route to the result
\item \nolinkurl{deep/interp-check/} --- raw output of the verification runs
\item \nolinkurl{scratch/interp-check/} --- the verification code
\item \nolinkurl{scratch/interp/code/} --- the earlier builds, including the Routley--Meyer frame
in \texttt{dipcheck.py}, which Section~8 cites by that path
\item \nolinkurl{review-interp/PACKET.md} --- the fixed set of files given to the reviewer
\item \nolinkurl{deep/interp/sources/LP-1995-03.pdf} --- the primary source. This one is not ours
to republish: it is \'Swirydowicz's research report. Every table it supplies is
reproduced in Section~3 above, so a reader does not need the scan to check the
work.
\end{itemize}

% \appendix, but the heading keeps the number 11 that the published version prints.
\appendix
\setcounter{section}{10}\renewcommand{\thesection}{\arabic{section}}
\section{Appendix}

This section holds the technical backing, for readers who want it: a glossary, and
the two arguments that Sections~3 and 4 summarise in a sentence each.

\subsection{Glossary}

Each entry gives the sense used in this note.

\begin{itemize}
\item \textbf{logic}: a fixed set of rules saying which formulas are proved outright and which
arguments count as valid.
\item \textbf{matrix}: a table of values with its operations, together with a list of which of
those values count as true.
\item \textbf{designated}: the formal word for ``counts as true''; here the designated values are
$\{{\mathrm{a}}, {\mathrm{b}}, {\mathrm{a} \wedge \mathrm{b}}, 1\}$.
\item \textbf{valuation}: an assignment of one matrix value to each variable; the tables then
give every formula a value.
\item \textbf{interpolant}: the go-between formula the DIP asks for, built only from shared
variables, following from the premises and giving the conclusion.
\item \textbf{constant}: a symbol with a fixed value built into the language, such as $\mathrm{t}$ or
$\mathrm{f}$. The language here has none.
\item \textbf{theorem} (of a logic): a formula the logic proves outright, from no premises.
\item \textbf{algebra}: a set of values with operations on them. The eight-element table is one.
\item \textbf{subalgebra}: a part of an algebra closed under its operations, so applying them to
members never takes you outside the part.
\item \textbf{congruence}: a way of sorting the elements into groups that the operations respect.
\item \textbf{quotient}: the smaller algebra you get by treating each such group as one element.
\item \textbf{unit}: an element that leaves every other one alone, as $1$ does in
multiplication.
\item \textbf{absorbing}: an element that swallows every other one, as $0$ does in
multiplication.
\item \textbf{term}: a formula read as a recipe for computing a value from its variables.
\end{itemize}

\subsection{Why the four values that count as true are not a free choice}

\'Swirydowicz's Lemma~4(i), on printed page~3 and credited to Dziobiak (1983), says
that for a matrix of this kind the designated set is fixed by the values
$x \rightarrow x$. It is the smallest set that holds all of them, is closed under $\wedge$,
and holds everything above any of its members. In this matrix the largest value lying
below every $x \rightarrow x$ is ${\mathrm{a} \wedge \mathrm{b}}$. The set that grows from ${\mathrm{a} \wedge \mathrm{b}}$ under those
rules is exactly the printed $\{{\mathrm{a}}, {\mathrm{b}}, {\mathrm{a} \wedge \mathrm{b}}, 1\}$.

\subsection{Why the algebraic reading gives the same logic}

Fussner and Tedder approach the same logic from the algebraic side. For them it is
the extension of R matching the \emph{variety} of algebras the matrix generates. That
is the smallest class containing the matrix and closed under subalgebras, products
and quotients. The two descriptions give the same theorems. Both are extensions of R
by extra axioms, with the same two rules, and such an extension is fixed by its
theorems. So they are the same logic, with the same $\vdash$. On their reading a
formula is a theorem when its algebraic translation holds throughout the variety. And
an equation holds throughout the variety a single algebra generates exactly when it
holds in that algebra. The translation itself is the standard bridge for
constant-free R, due to Font and Rodr\'iguez (1990), which Fussner and Tedder rely on
too. That paper was not consulted directly here. \'Swirydowicz states on his printed
page~3 that R is algebraizable, citing Blok and Pigozzi (1989), and points to Font
and Rodr\'iguez for an equational description of the same variety. So facts 1 to 3 hold
on both readings. Nothing in Sections~5 and 6 depends on choosing one.

\end{document}